\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\FF}{\mathbb F}
\newcommand{\leg}[1]{\left(\frac{#1}p\right)}
\usepackage{booktabs}
\allowdisplaybreaks[1]
\newcommand{\GG}{\Gamma_p}
\newcommand{\QQ}{\mathbb Q}

\title[Split recurrences for three binomial transforms]{Split recurrences for three Ap\'ery-like binomial transforms via Jacobi sums}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Split recurrences for three Ap\'ery-like binomial transforms via Jacobi sums},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We prove the three split-prime recurrences in Z.-H. Sun's Conjecture~3.9 for every positive odd multiplier. A rational parameter change turns the logarithm of a binomial transform into a hypergeometric primitive. Permutation of a pair of fractions under multiplication by the prime gives a one-step congruence, even when the multiplier is divisible by the prime. A Jacobi sum of residue degree one or two identifies the unit root.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
For $0<\alpha<1$ rational, a nonzero scale $B$ and $n\ge0$, put
\[
 G_n(\alpha,B)=B^n\sum_{k=0}^n(-1)^k\binom nk
 \frac{(\alpha)_k(1-\alpha)_k}{(k!)^2},\qquad
 H(N)=G_{(N-1)/2}(\alpha,B)\quad(N>0\text{ odd}).
\]
Here $(x)_k=\prod_{i=0}^{k-1}(x+i)$ with empty product one. For $\alpha=1/d$ and $B=B_d$ in the table below these are the three sequences $G_n^{(d)}$ of Z.-H. Sun \cite[\S3]{Sun}. Their split-prime recurrences are asked for in \cite[Conjecture~3.9]{Sun}. The factorial products appearing in their definitions are recovered directly from the ratios of consecutive terms.

Huimin Zheng \cite[Theorem~1.1 and \S\S2--4]{Zheng} proves the corresponding statement for $d=2$, $B=16$, by a modular parameter and an integral change of the formal logarithm. We use the same principle of transfer. Here a rational change of coordinate makes the coefficients products of two rising factorials. The intensive arithmetic step is to determine the trace, for which the first digit suffices after the norm and field are fixed. At that digit we use earlier evaluations by Sun \cite[Theorems~3.7--3.8]{Sun} and Sun and Ye \cite[Theorems~1.5 and 1.13]{SY}. Those evaluations are credited at the point of use.

\subsection*{Main results}
Normalize $v_p(p)=1$ and write $\leg{B}$ for the quadratic character of a $p$-adic unit. The gamma function used below is Morita's continuous extension of $\GG(n)=(-1)^n\prod_{1\le j<n,\,p\nmid j}j$ on positive integers.
Set $a=\alpha/2$, $b=(1-\alpha)/2$.
\begin{introtheorem}[A permuted pair]\label{A}
Let $p$ be odd, $a,b\in\Zp$, $B\in\Zp^\times$. Suppose the multiset $\{pa,pb\}$ modulo one equals $\{a,b\}$. Put
\[
 U=\leg{-4B}
 \frac{\GG(a)\GG(b)}{\GG(1-a)\GG(1-b)\GG(1/2)^2}.
\]
Then for all positive odd integers $m$ and $r\ge1$,
\[
 H(mp^r)-U H(mp^{r-1})\in p^{r+v_p(m)}\Zp.
\]
\end{introtheorem}
The proof is in \S\ref{ratio}.

\begin{introtheorem}[Sun's three recurrences]\label{B}
For an odd prime $p$ take $\alpha=1/d$, $B=B_d$ and a representation from the corresponding row. Let $T=\epsilon(4x^2-2p)$, where
\[
\begin{array}{c|r|c|c|c}
d&B_d&p&\text{residue condition}&\epsilon\\\hline
3&27&x^2+3y^2& p\equiv1\pmod3&(-1)^{(p-1)/2}\\
4&64&x^2+2y^2& p\equiv1,3\pmod8&1\\
6&432&x^2+4y^2& p\equiv1\pmod4&1
\end{array}
\]
For every positive odd $m$ and $r\ge2$,
\[
 H(mp^r)-T H(mp^{r-1})+p^2H(mp^{r-2})\in p^{r+v_p(m)}\Zp .
\]
In these cases $U$ of Theorem~\ref{A} is the unit root of $X^2-TX+p^2$.
\end{introtheorem}
See \S\ref{identify}. The additional exponent $v_p(m)$ is the effect of writing the index with all its powers of $p$ exposed. We do not count it as an independent strengthening of the all-multiplier statement.

\section{Proof strategy and dependencies}
The first part of the argument never chooses a quadratic field. The two questions about the field and the sign arise only when replacing $U$ by a rational recurrence.
\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\small},box/.style={draw,rounded corners=2pt,text width=37mm,inner sep=4pt},ext/.style={box,dashed,draw=citeblue},main/.style={box,thick,fill=black!6},arr/.style={-{Stealth[length=2mm]}}]
\node[box] (a) at (-4.7,0) {Quadratic parameter\\Lemma~\ref{coordinate}};
\node[box] (b) at (0,0) {Gamma ratio\\Lemma~\ref{gamma}};
\node[ext] (c) at (4.7,0) {Gauss sums\\\cite{GK}};
\node[box] (d) at (-4.7,-1.6) {Integral substitution\\Lemma~\ref{subst}};
\node[main] (e) at (0,-1.6) {Theorem~\ref{A}\\One step};
\node[box] (f) at (4.7,-1.6) {Norm and field\\Lemma~\ref{field}};
\node[ext] (g) at (-4.7,-3.2) {First-digit inputs\\\cite{Sun,SY}};
\node[box] (h) at (0,-3.2) {First digit\\Lemma~\ref{digit}};
\node[main] (i) at (2.35,-4.8) {Theorem~\ref{B}\\Trace recurrence};
\foreach \s/\t in {a/d,b/e,d/e,c/f,e/h,g/h,h/i,f/i}\draw[arr](\s)--(\t);
\end{tikzpicture}
\end{center}
Thin boxes are internal arguments, dashed boxes are external evaluations and thick boxes indicate the principal results.

\section{A rational coordinate for the logarithm}
We work over a field of characteristic zero. All power series identities are formal at zero. A series with linear coefficient one and zero constant term will be called a strict coordinate.
\begin{lemma}\label{coordinate}
Write $w=v/(1-Bv^2)$. Then
\[
 \sum_{N>0\ {\rm odd}}\frac{H(N)}N v^N=M(w),\qquad
 M(w)=\sum_{N>0\ {\rm odd}}\frac{h(N)}N w^N ,
\]
\[
 h(2k+1)=(-4B)^k\frac{(1-a)_k(1-b)_k}{(k!)^2}.
\]
\end{lemma}
\begin{proof}
Call the left side $L(v)$. For $F(t)={}_2F_1(\alpha,1-\alpha;1;t)$, summing the binomial transform gives
\[
 L'(v)=\frac{F(t)}{1-Bv^2},\quad t=\frac{-Bv^2}{1-Bv^2},
 \qquad z=4t(1-t)=-4Bw^2 .
\]
Indeed $\sum_{n\ge k}\binom nk u^n=u^k/(1-u)^{k+1}$. We verify the two classical Gauss transformations used here. The coefficient recurrence gives
$t(1-t)F''+(1-2t)F'-\alpha(1-\alpha)F=0$. With $F(t)=Y(z)$, $z'=4(1-2t)$, $z''=-8$, the equation after division by four is
\[
 z(1-z)Y''+(1-3z/2)Y'-abY=0.
\]
On putting $Y=(1-z)^{1/2}Z$ the coefficients of $Z'$ and $Z$ become $1-5z/2$ and $-(1-a)(1-b)$. In detail, the logarithmic derivative of the factor is $-1/(2(1-z))$ and its second derivative divided by itself is $-1/(4(1-z)^2)$. Since $Z(0)=1$, comparison of coefficients now gives
$Z(z)=\sum_{k\ge0}(1-a)_k(1-b)_kz^k/(k!)^2$.
Finally $(1-z)^{1/2}=1-2t$ and $dw/dv=(1+Bv^2)/(1-Bv^2)^2$, so that $dL/dw=Z(z)$. Integration gives the claim.
\end{proof}

\begin{lemma}[Substitution]\label{subst}
Let $M(X)=\sum_{j\ge1}h_jX^j/j$ with $h_j\in\Zp$. Suppose that $M(X)-U M(X^p)/p$ is integral for some $U\in\Zp$. The same assertion holds for $M(g(X))$ for every $g\in X\Zp[[X]]$.
\end{lemma}
\begin{proof}
The two arguments $g(X)^p,g(X^p)$ agree modulo $p$. If $A-B\in p\Zp[[X]]$, the $i$th term in the binomial expansion of $A^j-B^j$ has valuation at least $i+v_p(j)-v_p(i)$ for $i>0$, by $i\binom ji=j\binom{j-1}{i-1}$. Thus $M(g(X)^p)-M(g(X^p))$ belongs to $p\Zp[[X]]$. Substitution proves the assertion.
\end{proof}

\section{The one-step congruence}\label{ratio}
For $x\in\Zp$, the generalized binomial coefficients are integral by continuity from the nonnegative integers. In particular both $h(N)$ and $H(N)$ are integral. The nonzero factors of $h(N)$ make all ratios below defined. For clarity, the gamma facts used in the next calculation can be read off the definition. Among units modulo $p^s$ the product is $-1$ by inversion, since only $\pm1$ are self-inverse. A full block of length $p^s$ contributes also a sign $-1$. Consequently $\GG$ extends continuously and respects congruences modulo $p^s$. It takes unit values and
\[
 \GG(x+1)/\GG(x)=
 \begin{cases}-x&x\in\Zp^\times,\\-1&x\in p\Zp.\end{cases}
\]
In particular $\GG(x)\GG(1-x)=\pm1$. This holds at zero since $\GG(0)=1$ and $\GG(1)=-1$, and the recurrence changes the product only by a sign along the integers. Continuity gives the general case.

\begin{lemma}\label{gamma}
Under the pair hypothesis of Theorem~\ref{A}, for every positive odd $N$,
\[
 h(pN)/h(N)\equiv U\pmod{p^{1+v_p(N)}}.
\]
\end{lemma}
\begin{proof}
Write $s=1+v_p(N)$, $n=(N-1)/2$ and $k=pn+(p-1)/2$. Choose a permutation $a',b'$ of $a,b$ with $pa'\equiv a$, $pb'\equiv b$ modulo one. The least positive integer $j$ with $j-a\in p\Zp$ is $p(1-a')+a$. It lies in $(p/2,p]$ since $a'<1/2$ and $pa'-a$ is an integer greater than $-1$. For either numerator there are exactly $n$ such factors among $1\le j\le k$ and their product is $p^n(1-a')_n$ or $p^n(1-b')_n$. The corresponding factorial contribution is $p^n n!$ twice. They cancel the ratio of the lower-index rising factorials exactly, even when those have positive valuation.

For the remaining unit factors apply the gamma recurrence, with $(k+1-a,k+1-b,k+1)\equiv(b,a,1/2)\bmod p^s$. The signs cancel, giving
\[
 \frac{h(pN)}{h(N)}\equiv(-4B)^{(p-1)N/2}
 \frac{\GG(b)\GG(a)\GG(1)^2}{\GG(1-a)\GG(1-b)\GG(1/2)^2}
 \pmod{p^s}.
\]
Euler's criterion writes $(-4B)^{(p-1)/2}=\leg{-4B}(1+pz)$ for $z\in\Zp$. The binomial estimate in Lemma~\ref{subst} and oddness of $N$ finish the proof.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{A}]
By Lemma~\ref{gamma}, $h(pN)-Uh(N)$ is divisible by $pN$ in $\Zp$. At degrees prime to $p$ the denominators are units. Even degrees have zero coefficient. Hence $M(w)-U M(w^p)/p$ is integral. Apply Lemmas~\ref{coordinate} and \ref{subst} and extract degree $mp^r$ in $L(v)-U L(v^p)/p$.
\end{proof}

\section{Identification by norm and reduction}\label{identify}
For $d=3,4,6$ set $D=2d$. The pair $(a,b)$ is $(1,d-1)/D$.
In the three rows the possible residues of $p\bmod D$ are respectively $1$, $1,3$ and $1,5$. The order $f$ of $p$ modulo $D$ is therefore either one or two, and when it is two multiplication by $p$ interchanges the entries. In particular the hypotheses of Theorem~\ref{A} hold.
\begin{lemma}\label{field}
For each row the unit $U$ belongs to the imaginary quadratic field $K$ of discriminant $-3,-8,-4$, respectively, with the embedding at the chosen prime over $p$. It is integral over $\mathbb Z$ and $U\bar U=p^2$.
\end{lemma}
\begin{proof}
Take $q=p^f$ and let $\omega$ be the Teichm\"uller character of $\FF_q^\times$, relative to our fixed embedding in $\overline{\QQ}_p$. Extend nontrivial characters by zero at the origin. Put
\[
 \lambda=\omega^{-(q-1)a},\quad \mu=\omega^{-(q-1)b},
 \quad J=\sum_{s\in\FF_q}\lambda(s)\mu(1-s).
\]
All three characters $\lambda,\mu,\lambda\mu$ are nontrivial since $0<a,b<a+b=1/2$. For $g(\nu)=\sum_x\nu(x)\zeta_p^{\operatorname{Tr}(x)}$, with trace to $\Fp$, one has $g(\lambda)g(\mu)=Jg(\lambda\mu)$. Indeed group by $x+y$, whose zero term vanishes by nontriviality of the product, and divide $x$ by the nonzero sum. Also $|g(\nu)|^2=q$ for any nontrivial character: after writing $x=ty$ in the double sum the inner additive sum over nonzero $y$ equals $q-1$ at $t=1$ and $-1$ otherwise.

Use the Gross--Koblitz formula \cite{GK} with the compatible choice of $\pi^{p-1}=-p$. For $u=a,b,1/2$ and $u_i=\{p^i u\}$ it gives
\[
 g(\omega^{-(q-1)u})=-\pi^{(p-1)\sum_{i=0}^{f-1}u_i}
                  \prod_{i=0}^{f-1}\GG(u_i).
\]
The parameters have denominators dividing $q-1$. Each pair of fractional parts sums to $1/2$, so the powers of $\pi$ cancel and
\[
 J=-\left(\frac{\GG(a)\GG(b)}{\GG(1/2)}\right)^f,\qquad
 U=\pm J^{2/f}
\]
by the reflection product above. This also proves algebraic integrality, as $J$ is a sum of roots of unity and zeros. It lies in $\QQ(\zeta_D)$. At $d=3$ this is $K$. At $d=4,6$ the automorphism with exponent $d-1$ interchanges $\lambda,\mu$ and fixes $J$ by $s\mapsto1-s$. Its fixed quadratic field contains $\zeta_8+\zeta_8^3=\sqrt{-2}$ for $d=4$, and $\zeta_{12}^3=i$ for $d=6$. Thus it is precisely $K$. Finally $J\bar J=q$ by the Gauss sum calculation, proving the norm assertion.
\end{proof}

\begin{lemma}\label{digit}
In the three rows, $U\equiv4\epsilon x^2\bmod p$.
\end{lemma}
\begin{proof}
Theorem~\ref{A} at $m=r=1$ gives $U\equiv H(p)$. Set $l=(p-1)/2$ and $A_d(k)=B_d^k(1/d)_k(1-1/d)_k/(k!)^2$. Since $(-1)^k\binom lk\equiv\binom{2k}k/4^k$ for $k<p$ and $B_d$ is a unit,
\[
 H(p)\equiv \leg{B_d}\sum_{k=0}^{p-1}\binom{2k}k
                   \frac{A_d(k)}{(4B_d)^k}\pmod p .
\]
For $d=4,6$ the products $A_d(k)$ equal $\binom{2k}k\binom{4k}{2k}$ and $\binom{3k}k\binom{6k}{3k}$, respectively, by factorial cancellation. The first sum has base $256$ and character one. The second has base $1728$ and character $\leg3=\leg{-3}$ because $p\equiv1\bmod4$. The evaluations of Sun and Ye \cite[Theorems~1.5, 1.13]{SY}, reduced modulo $p$, give $4x^2$ in each case. The small case $p=3,d=4$ also follows from $G_1=52\equiv1\bmod3$.

For $d=3$ the sum is the specialization at $t=1/2$ of
\[
 \sum_{k<p}\frac{(1/2)_k(1/3)_k(2/3)_k}{(k!)^3}
            (4t(1-t))^k
 \equiv \left(\sum_{k<p}\binom{2k}k\binom{3k}k(t/27)^k\right)^2\pmod p .
\]
To verify the identity, apply the first change of variable in Lemma~\ref{coordinate}, then Clausen's square formula \cite[(16.12.2)]{NIST} with $a=1/6,b=1/3$. The infinite series agree through degree $p-1$, since the change has zero constant term. Modulo $p$ both summands truncate at index $(p-1)/3$ because the parameter $1/3$ contributes a factor of $p$ at the next step. Both polynomials thus have degree below $p$. Sun \cite[Theorems~3.7 and 3.8, at $-27$]{Sun} gives the unsquared sum at $t=1/2$ as $2x$ after choosing $x\equiv1\bmod3$: the denominator in the binomial transform is $27-(-27)=54$. Finally $\leg{27}=\leg{-1}$ at $p\equiv1\bmod3$ by quadratic reciprocity. This proves the last row needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
Write $\eta=x+y\sqrt{-3},x+y\sqrt{-2},x+2iy$ respectively. It has norm $p$ and $p$ splits in $K$, since it is unramified and the displayed quadratic form represents $p$. Of $\eta,\bar\eta$ precisely one, say $\beta$, is a unit in the chosen embedding. Then $V=\epsilon\beta^2$ has norm $p^2$, trace $T$, and $V\equiv4\epsilon x^2\bmod p$ since the other factor of $p$ reduces to zero. Lemmas~\ref{field} and \ref{digit} show that $U,V$ generate the same ideal in the maximal order, the square of the other prime over $p$. Their quotient is a global unit congruent to one at the chosen place. In an imaginary quadratic field the unit group is finite, since it is a lattice intersected with the unit circle. Its order here is $6,2,4$ respectively, prime to $p$. A root of unity of such order $n$ congruent to one at this prime equals one, since otherwise the sum of its first $n$ powers, starting at exponent zero, would vanish and reduce to $n$. Thus $U=V$.

Using $T=U+p^2/U$, the desired difference is
\[
 \big(H(mp^r)-U H(mp^{r-1})\big)
 -\frac{p^2}U\big(H(mp^{r-1})-U H(mp^{r-2})\big).
\]
The two terms have valuations at least $r+v_p(m)$ and $r+1+v_p(m)$ by Theorem~\ref{A}. This concludes Theorem~\ref{B}.
\end{proof}

The one-step theorem also allows other scales. Replacing $B_d$ by $cB_d$ for a unit $c$ multiplies the root and trace by $\leg c$, leaving the norm unchanged.

\section{Examples and reproducibility}
At $p=3$, $d=4$ one has $T=-2$, $G_1=52$ and $G_4=10686244$. Thus $G_4+2G_1+9G_0$ vanishes modulo nine. At $d=3$, $p=7$, $x=-2$ one obtains $T=-2$ since the character is negative.
\subsection*{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R2/code}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

Run \texttt{python -B g81.py} with Python 3.12. The recurrence of \cite[Theorem~3.1]{Sun} computes each list through index $2200$ with exact division checks. There are 84 split tests for primes through 43, including $p\mid m$. In \texttt{dualcheck83.cu} the three final entries are the residues $H(p)$ at the three scales. Each divisor is a square of a unit. The run across 5,131 primes from $5$ through $49,999$ on an RTX 3050 used \texttt{dualcheck83.py} for an independent binomial calculation through $251$. The large run tests the first digit. Arbitrary heights are covered by the proof.
\subsection*{Provenance statement}
ChatGPT and Codex assisted with derivation, testing, bibliography and drafting. Review by a human is pending. No formal verification or absolute priority claim is made.

\end{document}